\documentclass[11pt]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\norm}[1]{\lVert#1\rVert}
\title{Passive quantum recognition of conformal geometry with shared matter}
\author{Lin Tao\\\small Independent Researcher, Shanghai, China\\
\small ORCID: \href{https://orcid.org/0009-0004-1291-515X}{0009-0004-1291-515X}}
\date{January 2, 2027}
\hypersetup{pdftitle={Passive quantum recognition of conformal geometry with shared matter},pdfauthor={Lin Tao}}
\begin{document}
\maketitle
\begin{abstract}
In a calibrated static four-dimensional conformal cylinder, an unknown ordinary scalar potential can compensate a change in geometry exactly for one massive free field. Even all matched exterior quantum instruments in the ground or thermal state cannot distinguish this family. For a second known mass sharing the potential, the ground expectation of one translated bounded local Weyl observable instead determines the entire conformal profile from an open interval of translations. An exact Laplace transform of a half-line Weyl function gives the inverse. Finite deterministic records retain exact aliases, even along an adaptive path at the fixed flat reference; bounded noise on the full curve has a logarithmic reconstruction lower bound. A single continuous private random translation distinguishes every fixed nonflat profile from flat with exact expectation data, but cannot reconstruct it. These distinctions depend on the external-background, shared-potential and preparation contracts.
\end{abstract}

\section{Model and observation contract}
Let $\Sigma=\R_x\times S^1_{R_0}\times S^1_Z$, with $\phi$ of period $2\pi$ and $z$ of fixed period $Z>0$, $R_0>0$. The calibrated metrics are
\[
 g_0=-dt^2+dx^2+R_0^2d\phi^2+dz^2,\qquad g_a=a(x)^2g_0.
\]
The positive smooth scale $a$ equals one outside a fixed compact subinterval of $(0,L)$, with fixed positive lower and upper bounds and a uniform $C^2$ cap. The class contains a sufficiently small $C^2$ neighborhood of flat among smooth variations supported in a fixed free interior interval $I$. All clocks, transverse periods, field couplings and exterior labels are calibrated and common. The external electromagnetic field is zero, so a charged free field is two identical real components; display one. Fix squared mass $\mu>0$ and real curvature coupling $\xi$. The scalar curvature is $-6a''/a^3$ in our convention. Set the ordinary real scalar within each world to
\begin{equation}
 V_a=\frac{\mu+(6\xi-1)a''/a}{a^2}-\mu . \label{eq:V}
\end{equation}
It may vary across worlds but is shared by probe species within a world. Impose finite scalar bounds and $\mu+V_a>0$, with strict slack at flat; small smooth $C^2$ variations are legal by continuity of \eqref{eq:V}.

We use the global extension with $t,x\in\R$, not quantization on a timelike boundary. The complete ultrastatic base has Cauchy surfaces $t=\mathrm{const}$, and the positive conformal multiplier preserves causal cones and Cauchy surfaces. Accessible local regions lie where $a=1$ on a neighborhood. Instruments are matched by local field labels, common lab systems and free translations. They cannot use a world-dependent inaccessible coupling. States are actual stationary positive-frequency grounds, or for the first species quasifree thermal states at the same fixed inverse temperature. A second species has squared mass $\mu+\Delta$, $\Delta>0$, and the same $\xi,V_a$ within each world.

\section{Exact quantum equivalence for the first species}
\begin{theorem}
All admissible profiles yield identical complete matched exterior quantum records of the first species, with its ground or specified KMS state. Nonisometric admissible worlds have identical laws for every finite adaptive exterior instrument protocol, all outcomes and common independent ancillas included.
\end{theorem}
\begin{proof}
The physical action is
\[
 S_a[\Phi]=-\tfrac12\int [g_a^{ij}\partial_i\Phi\partial_j\Phi+
 (\mu+V_a+\xi\operatorname{Scal}(g_a))\Phi^2]\,d\operatorname{vol}_{g_a}.
\]
The operator $P_a=\Box_{g_a}-\mu-V_a-\xi\operatorname{Scal}(g_a)$ obeys
\begin{equation}
 P_a(a^{-1}u)=a^{-3}P_0u,\quad
 P_0=-\partial_t^2+\Delta_0-\mu,\quad
 \Delta_0=\partial_x^2+R_0^{-2}\partial_\phi^2+\partial_z^2. \label{eq:inter}
\end{equation}
Indeed its radial derivative part is $a^{-2}(\partial_x^2+2a'/a\,\partial_x)$, and the effective mass is $a^{-2}(\mu-a''/a)$. Write $b=a'/a$. In the rescaled action the radial and mass terms satisfy
\[
 (u_x-bu)^2+(\mu-a''/a)u^2=u_x^2+\mu u^2-\partial_x(bu^2).
\]
The divergence integrates to zero since $b$ has compact support. Relative to $d\Sigma_0=R_0\,dx\,d\phi\,dz$, physical momentum is $a^2\Phi_t=a u_t$. The canonical map $(u,p)\mapsto(a^{-1}u,ap)$ preserves both the symplectic form and time-translation Hamiltonian. All modes are retained.

The retarded and advanced inverses satisfy $G_a^\pm f=a^{-1}G_0^\pm(a^3 f)$ by \eqref{eq:inter} and causal-support uniqueness. Their differences $E_a$ obey
\[
 \int f E_ag\,d\operatorname{vol}_{g_a}
 =\int a^3 f E_0(a^3g)\,d\operatorname{vol}_{g_0}.
\]
Thus $\alpha(W_a(f))=W_0(a^3 f)$ preserves the Weyl relations and adjoints, and descends to the equation-of-motion quotient by $a^3P_af=P_0(af)$. Its inverse multiplies labels by $a^{-3}$. Exterior local labels are unchanged and $\alpha$ commutes with time translations.

The positive-frequency operator $K_0=-\Delta_0+\mu\ge\mu$ gives the usual vacuum characteristic function in Cauchy-data Weyl labels $(u,p)$,
\[
 \omega_0(W(u,p))=\exp[-(\langle u,K_0^{1/2}u\rangle+
 \langle p,K_0^{-1/2}p\rangle)/4].
\]
The canonical Hamiltonian equality gives exactly this physical curved ground after transport, $\omega_a=\omega_0\circ\alpha$. At fixed inverse temperature $\beta$ the thermal covariance has the factor $\coth(\beta K_0^{1/2}/2)$ in both terms; the time-translation intertwiner preserves KMS. The two-point distributions satisfy
\[\omega_a^{(2)}(X,Y)=a(x_X)^{-1}a(x_Y)^{-1}\omega_0^{(2)}(X,Y).\] The base stationary ground/KMS has the Hadamard wavefront relation by \cite{SVW}; multiplying by smooth positive factors preserves that relation, since the positive conformal symbol rescales null bicharacteristics by positive parametrization. No implementability in an unrelated fixed reference representation is assumed: the state-preserving isomorphism yields a GNS unitary by mapping the dense vectors $\pi_a(A)\Omega_a$ to $\pi_0(\alpha A)\Omega_0$.

For an outcome branch, let $J_{i,y\mid\mathrm{past}}$ be the Heisenberg CP event map including common lab operations and free evolution. Each matched local Kraus operator intertwines by multiplicativity, and the same holds for matched localized normal CP instruments in the identified representations. Tensor with the identity on a common independent reference system. The probability of the branch is the initial state applied to $J_1\cdots J_n(1)$. Intertwining gives equality, including conditional histories with the same feedback, and cylinder probabilities give equality for measurable events. Induction gives equality of stopping and postselection probabilities; common private seeds can be averaged. This is not an assertion about arbitrary inaccessible operations or unmatched global preparations.

A nonzero small compact scale bump has nonzero scalar curvature somewhere, hence cannot be isometric to flat. For a scalar target differing by $d_*>0$, the common estimator law and triangle inequality force worst expected absolute error at least $d_*/2$. The minimax binary error is at least $1/2$.
\end{proof}

\section{A passive second-mass ruler}
The same transformation for the second mass now adds $\Delta a^2u^2$ to the Hamiltonian. Its full self-adjoint squared-frequency operator is
\begin{equation}
 K_a=-\Delta_0+\mu+\Delta a^2\ge\mu, \label{eq:K}
\end{equation}
of usual $H^2$ domain, with bounded smooth potential. The stationary ground exists by positive-frequency construction and is Hadamard \cite{SVW}. Fix nonzero nonnegative $\psi\in C_c^\infty(-r,r)$ and $J=[s_-,s_+]$, $r<s_-<s_+$, in the common left exterior. The calibrated spatial smear is $f_s=(2\pi R_0 Z)^{-1/2}\psi(x+s)$. In the collar the field and volume are identical. The bounded local observable $C_s=(W(f_s)+W(f_s)^*)/2$ uses $W(f_s)=\exp(i\Phi(f_s))$; $E_\pm=(1\pm C_s)/2$ are valid effects. Averaging over global charge rotations preserves its expectation in the invariant state. For the spacetime-test algebra, a compact equal-time momentum smear is represented by the KG source obtained from a short-time solution multiplied by a smooth time step; its support remains in the unchanged collar tube. This is a common calibrated source.

With $M^2=\mu+\Delta$, $w_a=\Delta(a^2-1)$, the oscillator covariance gives
\begin{equation}
 v_a(s)=\tfrac12\langle\psi(\cdot+s),(-\partial_x^2+M^2+w_a)^{-1/2}\psi(\cdot+s)\rangle,
 \qquad \chi_a(s)=\langle C_s\rangle=e^{-v_a(s)/2}. \label{eq:v}
\end{equation}
The constant transverse smear selects an invariant mode, not a truncation of the field. The positive gap gives $\chi_a\ge e^{-\norm{\psi}_2^2/(4\sqrt\mu)}>0$. We observe exact or bounded-error real expectations, not individual quantum shots or imaginary-time responses.

\begin{lemma}
Let $m_a(-\kappa^2)$ be the logarithmic derivative at $0$ of the right decaying solution of $U''=(\kappa^2+w_a)U$ for $\kappa\ge M$. Define $\rho_a=(\kappa+m_a)/(\kappa-m_a)$ and $H(\kappa)=\int\psi(u)e^{\kappa u}\,du>0$. Then $|\rho_a|<1$ and
\begin{equation}
 v_a(s)-v_1=\frac1{2\pi}\int_M^\infty
 \frac{\rho_a(\kappa)H(\kappa)^2}{\sqrt{\kappa^2-M^2}}
 e^{-2\kappa s}\,d\kappa . \label{eq:laplace}
\end{equation}
\end{lemma}
\begin{proof}
Since $\kappa^2+w_a\ge\mu>0$, the positive right decaying solution remains positive with negative derivative as one continues left (while positive its second derivative is positive and its derivative becomes more negative to the left). Thus $m_a<0$. The left-side resolvent kernel for $x,y\le0$ is
\[
 \frac{e^{-\kappa|x-y|}+\rho_a e^{\kappa(x+y)}}{2\kappa}.
\]
Its derivative jump at $x=y$ is $-1$, it decays at the left end and its derivative/value ratio at $0$ is $\kappa(\rho_a-1)/(1+\rho_a)=m_a$, allowing continuation by the right decaying solution. Positivity gives uniqueness. Flat has $m_1=-\kappa$, $\rho_1=0$. This is a resolvent below the spectrum, including any bound-state effects. The norm-convergent spectral formula
$K^{-1/2}=\pi^{-1}\int_0^\infty t^{-1/2}(K+t)^{-1}\,dt$
applied in \eqref{eq:v}, subtracting flat and using $t=\kappa^2-M^2$, yields \eqref{eq:laplace}. The double smear gives $H^2e^{-2\kappa s}$; $dt=2\kappa\,d\kappa$. The endpoint root singularity is integrable and $H\le\norm{\psi}_1e^{\kappa r}$.
\end{proof}

\begin{theorem}
For fixed $\Delta>0$, the entire $\chi_a|_J$ determines the positive $a$ and hence its smooth $V_a$ exactly. The inverse for $a$ in supremum norm is uniformly continuous on the capped class at fixed gap.
\end{theorem}
\begin{proof}
Equation \eqref{eq:laplace} is holomorphic for $\Re s>r$. Equal positive expectations give equal real $v$ on $J$, hence equal transforms throughout the half-plane. At $s=s_0+i\tau$, $s_0>r$, the transform difference is the Fourier transform of an absolutely integrable exponentially damped density. Fourier uniqueness, $H>0$ and ODE continuity imply equal $\rho_a(\kappa)$ for all $\kappa>M$ and hence equal $m_a=\kappa(\rho_a-1)/(1+\rho_a)$. These energies lie below the half-line spectra of $-\partial_x^2+w_a$. Holomorphic continuation identifies the Weyl functions in the upper half-plane. Borg--Marchenko in Simon \cite[Theorem 1.1]{Simon} applies to these regular-endpoint limit-point half-line operators with bounded real compact potentials: the Weyl function determines $w_a$ a.e., hence by continuity everywhere. Thus $a=\sqrt{1+w_a/\Delta}$ and then \eqref{eq:V} determine the profile and scalar.

The uniform $C^2$ cap implies that the sup-norm closure of profiles on $[0,L]$ is compact, uniformly positive and of fixed perturbation support. Define \eqref{eq:v} on this auxiliary closure, still injective by the same inverse spectral proof for continuous potentials. The resolvent identity gives
\[
 \norm{K_a^{-1/2}-K_{\tilde a}^{-1/2}}
 \le \frac{\norm{w_a-w_{\tilde a}}_\infty}{\pi}
 \int_0^\infty\frac{t^{-1/2}}{(\mu+t)^2}\,dt.
\]
With fixed smear norm, the curve varies continuously in supremum norm; translation is continuous in $L^2$. A continuous injection from a compact space has uniformly continuous inverse on its image. For error $\eta$, any compatible profile is within the supremum of distances between pairs with record distance $\le2\eta$, tending to zero. This does not control derivatives of $a$ or $V_a$, nor provide a quantitative upper rate.
\end{proof}

\section{Finite menus and bounded error}
\begin{theorem}
Every predetermined menu of $n$ expectation tags admits exact aliases with $\norm{a-\tilde a}_\infty\ge c(n+1)^{-2}$, uniformly in the menu. With deterministic sup-norm noise $\eta$ on the whole fixed $J$ curve the minimax reconstruction risk is at least $c'/\log(C/\eta)^2$ for small $\eta>0$.
\end{theorem}
\begin{proof}
Place $n+1$ disjoint translates of a fixed smooth compact bump $b_0$ of sup norm one and halfwidth $h=c_0/(n+1)$ in $I$. On the boundary of the cube $[-1,1]^{n+1}$ set
\[
 a_p=1+\gamma h^2\sum_{j=1}^{n+1}p_j b_0((x-x_j)/h).
\]
At most one bump is active at each point; a fixed small $\gamma>0$ ensures uniform physical $C^2$ and $V_a$ slack. Antipodes have separation $2\gamma h^2$. The cube boundary is antipodally homeomorphic to $S^n$. The continuous map to the $n$ real expectations has equal values on some antipodes by Borsuk--Ulam (the no-tag case is immediate). This gives exact nonlinear equality and the risk lower bound by the triangle inequality.

For uniform curve error let $s_c=(s_-+s_+)/2$, $d_J=(s_+-s_-)/2$, and choose $d_J<R<s_c-r$. Equation \eqref{eq:laplace} with $|\rho|<1$ uniformly bounds the holomorphic $\chi_a$ on the complex disk of radius $R$ about $s_c$. The first $n$ real Taylor coefficients vary continuously with $p$: ODE continuous dependence on the bounded potential gives continuous $m$, and uniform exponential domination in \eqref{eq:laplace} permits Cauchy's coefficient formula. Apply Borsuk--Ulam instead to these $n$ coefficients. The Taylor remainder of the difference is bounded on $J$ by $2C_J(d_J/R)^n/(1-d_J/R)$. Choose $n$ proportional to $\log(C/\eta)$ large enough that this is at most $2\eta$. The common midpoint real curve is compatible with both worlds. Their separation gives the lower bound. No matching upper rate is asserted.
\end{proof}

\section{Adaptive versus private random testing of flatness}
\begin{theorem}
Every deterministic expectation-tag policy that terminates finitely on the fixed flat profile has a genuine nonflat alternative, arbitrarily close to flat, with exactly the same transcript. In contrast, one uniform private continuous translation in $J$ tests each fixed nonflat alternative with zero error at exact expectation precision. For fixed $\beta>0$ and $\Delta>0$, sufficiently small bounded deterministic per-tag error gives type II error at most $0.05$ uniformly over $\norm{a-1}_\infty\ge\beta$, with type I zero.
\end{theorem}
\begin{proof}
We need finite differential rank at the distinguished reference; the antipodal argument does not suffice. For $a=1+eb$ with $b\in C_c^\infty(I)$, the derivative of \eqref{eq:K} is $2\Delta b$. The norm-resolvent identity and fractional formula, with integrable dominator proportional to $t^{-1/2}(\mu+t)^{-2}$, give
\[
 Dv_1(s)[b]=-\frac{\Delta}{\pi}\int_0^\infty
 t^{-1/2}\langle R_0(t)f_s,b R_0(t)f_s\rangle\,dt ,
\]
where $R_0(t)$ is the flat second-mass resolvent. On $I$ its radial action is $H(\kappa)e^{-\kappa(x+s)}/(2\kappa)$, with the normalized constant transverse factor. Therefore
\begin{equation}
 Dv_1(s)[b]=-\frac{\Delta}{\pi}\int_I b(x)G_s(x)\,dx,
 \quad G_s(x)=\int_M^\infty
 \frac{H(\kappa)^2e^{-2\kappa(x+s)}}{2\kappa\sqrt{\kappa^2-M^2}}\,d\kappa.
 \label{eq:deriv}
\end{equation}
For any distinct finite $s_j$, if a row combination vanishes on all smooth supported $b$, then $\sum c_j G_{s_j}(x)=0$ on $I$. Holomorphic continuation in $x$ on their common right half-plane and Fourier uniqueness after exponential damping imply $\sum c_j e^{-2\kappa s_j}=0$ for every $\kappa>M$: the weight in \eqref{eq:deriv} is strictly positive there. Sort the tags and multiply by the inverse least exponential, then take $\kappa\to\infty$ to force successively $c_j=0$. Thus the finite derivative map is surjective and its kernel infinite-dimensional; no uniform conditioning under tag collisions is asserted.

Run the policy on flat and collect its $n$ distinct tags. Choose $b_1,\ldots,b_n$ with invertible derivative row matrix and a nonzero $h$ in the kernel. The map from $a_{t,z}=1+th+\sum z_jb_j$ to variance differences at those tags is $C^1$ near zero by the same resolvent calculus, with invertible $z$ derivative and zero $t$ derivative. The implicit function theorem gives $z(t)=o(t)$ solving all equations exactly. For small nonzero $t$, the profile is nonflat and legal in the true $C^2$ and ordinary-scalar slack. The no-tag case needs only a bump. Equal values on the flat path imply by induction the same choices, repeated readings, stop and output, even for discontinuous policies.

For uniform random $s\in J$ independent of the fixed world, $\chi_a(s)-\chi_1$ is a nonzero analytic function for each $a\ne1$ by continuum recognition. Its zeros have measure zero. Reject iff the exact reading differs. This is an ideal expectation query, not one physical shot. With error at most $\eta$ even chosen after seeing $s$, reject iff the observed difference exceeds $\eta$. Under flat there is no error; failure under an alternative implies $|\chi_a(s)-\chi_1|\le2\eta$. The compact closure of profiles separated from flat by $\beta$ has uniformly vanishing sublevel-set fractions as $\eta\downarrow0$. Otherwise choose $\eta_k\downarrow0$ and separated $a_k$ with fractions bounded below; a subsequence converges uniformly to a separated $a_*$. The bad sets are contained in sublevel sets of $|\chi_{a_*}-\chi_1|$ at thresholds $2\eta_k+\norm{\chi_{a_k}-\chi_{a_*}}_{\infty,J}\to0$. Their measure tends to that of the zero set of a fixed nonzero analytic function, zero, contradiction. No quantitative relationship between $\eta$ and $\beta$ follows. Without fixed positive separation, positive noise can mask arbitrarily small perturbations by forward continuity.
\end{proof}

A purely atomic private seed law cannot uniformly reliably test all nonflat worlds even with exact data, provided its deterministic paths terminate almost surely on flat. Choose a finite set of atoms of total mass at least $1-\zeta$. The union of their flat-path tags is finite. The implicit-function construction supplies one nonflat world matching all those paths, independently of the realized seed. If type I is $\alpha$, worst type II is at least $1-\zeta-\alpha$, hence at least $1-\alpha$ as $\zeta\downarrow0$. This is a different quantifier from a single continuously sampled real tag.

\begin{theorem}
In a true two-amplitude physical subprior, any Borel estimator from one independent translation and its exact scalar expectation (and optional extra independent randomness) has exact reconstruction probability zero for almost every amplitude pair.
\end{theorem}
\begin{proof}
Choose disjoint nonzero nonnegative smooth bumps $b_1,b_2$ in $I$ and a small open rectangle of amplitudes, $a_e=1+e_1b_1+e_2b_2$. For each fixed tag $\partial_{e_1}v_e<0$: the differentiated fractional resolvent integral uses positive multiplication $2\Delta a_e b_1$, and the actual radial resolvent of the nonnegative nonzero smear is strictly positive at each $x$. Indeed choose a constant coefficient $q_*$ above the shifted actual potential. Its strictly positive exponential convolution $u_*$ with the smear obeys $(-\partial_x^2+\mu+\Delta a_e^2+t)u_*\le\psi(\cdot+s)$. The actual inverse preserves positivity (test negative part in the weak equation), so its action on the smear is at least $u_*>0$. Thus $\partial_{e_1}\chi_e>0$ on the rectangle.

For fixed $s$, $e\mapsto(\chi_e(s),e_2)$ is one-to-one by monotonicity and locally has a Lipschitz inverse by the nonzero Jacobian. For fixed $s$ and estimator seed the success set in these coordinates has at most one $e_2$ for each observed scalar, because the two bump amplitudes determine the profile injectively. This Borel set has Lebesgue measure zero by Fubini; the inverse pulls it back to a null set (use a countable local chart cover). Integrate over the independent tag and estimator seed and apply Fubini again. Exact success probability vanishes for almost every amplitude pair. No claim about several adaptive randomized tags follows.
\end{proof}

\section{Scope and relation to earlier work}
The conformal mechanism is established: restricted classical-wave aliases occur in Liimatainen and Oksanen \cite{LO}, and conformal covariance of massless conformally coupled quantum fields in Pinamonti \cite{Pinamonti}. Here a massive field is not declared conformally invariant for fixed material; \eqref{eq:V} is essential. The calibrated classical cylindrical ramp construction \cite{cyl} concerns multi-probe rank and geometry/material ambiguity with active records. The present result extends the specific alias to complete matched quantum exterior experiments, and derives passive data \eqref{eq:laplace}, not assuming an observed Weyl function. The prior finite two-mass Weyl derivative experiment \cite{twomass} has another target and active readout. Null-vs-reconstruction contrasts for scattering, multiport and thermal models \cite{null} do not imply the fixed-flat differential rank \eqref{eq:deriv} here. Borg--Marchenko, analytic uniqueness, compactness and implicit-function arguments are standard tools.

Independent material retuning for each probe eliminates the ruler. Interior clocks, stress-tensor renormalization in the varying region, interacting fields, physical sourcing of $V_a$, backreaction and dynamical gravity are outside this contract. Equivalence of fixed-background field records is not equality of gravitational stress or action. In particular the finite-menu and bounded-noise lower bounds are for the indicated second-species scalar expectation interface, not arbitrary collective quantum measurements. The distinction between perfect idealized fixed-null testing and reconstruction does not imply a single-shot hardware theorem.

\paragraph{Reproducibility and disclosure.}
All proofs are analytic; no numerical fit or laboratory experiment is necessary. ChatGPT extensively assisted mathematical research, proof development, drafting and checking under the author's direction. Contact: \texttt{lintao\_mailbox@163.com}.

\end{document}